\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Loss}{\mathcal L}

\title{\Large Softmax Codes and Spherical Packing:\\
Exact Margins and Low-Temperature Self-Duality}
\author{K\"oksal Berkay Denkta\c{s}\\
\small \href{https://orcid.org/0009-0008-9261-1007}{ORCID 0009-0008-9261-1007}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Jiang et al.\ (ICML 2024) conjectured that Softmax codes---classifier configurations on the unit sphere $\Sph^{d-1}$ maximizing the minimum distance of each class weight from the convex hull of its competitors---coincide with optimal spherical packings (Tammes codes). I prove exact equality of their optimal values for every feature dimension $d\ge2$ and class count $K\ge2$: the maximum one-versus-rest margin equals $1 - s_{d,K} = \frac{1}{2}D_*^2$, where $s_{d,K}$ is the minimum signed spherical-code coherence and $D_*$ is the Tammes packing distance. The proof maps any positive-margin classifier--feature configuration to a spherical code in the same dimension by normalizing each matched class weight--feature midpoint. Contact pairs in the resulting code force exact feature--classifier alignment. Consequently, universal self-duality of HardMax optima is equivalent to the absence of Tammes rattlers in every optimal packing, removing the separate Softmax-rattler assumption of Jiang et al.; moreover, every Tammes code is a Softmax code, and the two optimizer sets coincide whenever every optimal Tammes code has at most one rattler. The value identity also tightens the fixed-dimensional margin decay from $O_d(K^{-1/(d-1)})$ to the sharp rate $\Theta_d(K^{-2/(d-1)})$. Finally, for the actual cross-entropy loss in the balanced spherical unconstrained feature model, every global minimizer exhibits exact within-class feature collapse at every positive temperature, and as temperature vanishes every accumulation point is self-dual and Tammes-optimal unconditionally---even when optimal packings contain rattlers. This selection theorem is established with an explicit exponential alignment rate $O_{K,g_*}(t^{(K-2)/2}e^{-tg_*/2})$ by selectively replacing the most misaligned classes with their normalized midpoints. All main geometric and cross-entropy theorems are formally verified in Lean~4.
\end{abstract}


\section{Introduction}

Late in training, the penultimate features and last-layer classifier weights of many deep classifiers settle into a highly symmetric configuration. Papyan, Han, and Donoho \cite{papyan} documented this phenomenon as \emph{neural collapse}: within-class features collapse to their class means (NC1), the class means form a regular simplex (NC2), and the classifier weights align with the class means (NC3, self-duality). Subsequent analyses of the unconstrained feature (or layer-peeled) model by Fang et al.~\cite{fang}, Zhu et al.~\cite{zhu}, and Lu and Steinerberger \cite{lu} explained this geometry under cross-entropy whenever the feature dimension $d$ satisfies $d \ge K - 1$, so that a regular simplex of $K$ classes embeds into $\R^d$.

In language models, retrieval systems, and face recognition, however, the number of classes $K$ routinely exceeds $d+1$. Liu et al.~\cite{liu} proposed a generalized neural collapse framework on the unit hypersphere to study this regime, and Jiang et al.~\cite{jiang} analyzed the balanced spherical unconstrained feature model directly. Passing to the zero-temperature limit of cross-entropy, Jiang et al.\ obtained a HardMax problem whose optimal classifiers are \emph{Softmax codes}: configurations $W=(w_1,\dots,w_K)$ on $\Sph^{d-1}$ maximizing the minimum Euclidean distance from each weight $w_k$ to the convex hull of the other weights. They conjectured that Softmax codes coincide with optimal spherical packings (solutions of the Tammes problem, which maximize the minimum pairwise chord distance) and proved this coincidence for $d=2$ and for the simplex regime $K \le d+1$ \cite[Theorem~3.8]{jiang}. Alcala et al.~\cite{alcala} recently extended the coincidence and universal self-duality to the orthoplex regime $d+2 \le K \le 2d$ via Radon's theorem, leaving the general regime $K > 2d$ open.

In this paper I resolve the exact optimal-value problem for all $d \ge 2$ and $K \ge 2$, sharpen the HardMax self-duality and margin-scaling theory, and prove unconditional low-temperature self-duality for the actual cross-entropy objective.

First, for every $d \ge 2$, $K \ge 2$, and sample count $n \ge 1$, the maximum worst-case HardMax margin $g_*$ and the optimal Softmax-code score $\max_W \delta(W)$ both equal $1 - s_{d,K} = \tfrac{1}{2} D_*^2$, the exact Tammes packing value in the same dimension $d$ (Theorem~\ref{thm:value}). The proof maps any positive-margin configuration $(W,H)$ to a spherical code on $\Sph^{d-1}$ by normalizing each matched midpoint $z_k = (w_k + h_k)/\norm{w_k + h_k}$ and projecting $z_i - z_j$ onto the unit direction joining $w_i$ and $w_j$ (Lemma~\ref{lem:mid}). Contact equality in the resulting code forces exact alignment $h_i = w_i$ and $h_j = w_j$, with a quantitative stability bound near contact (Proposition~\ref{prop:local}).

Second, contact rigidity yields an exact criterion for universal HardMax self-duality: every global HardMax optimizer is aligned---and, for $n \ge 2$, collapses within each class---if and only if every optimal Tammes code of size $K$ in $\Sph^{d-1}$ is free of Tammes rattlers, meaning vertices with no contact partner at distance $D_*$ (Theorem~\ref{thm:rattler}). This removes both the separate Softmax-rattler hypothesis and the optimizer-set equivalence assumption from \cite[Theorem~3.7]{jiang}. Moreover, every Tammes code is a Softmax code, and the two optimizer sets coincide whenever every optimal Tammes code has at most one rattler (Corollary~\ref{cor:sets}); unconditional set equality in the presence of two or more interacting rattlers remains open. Combined with classical spherical cap bounds \cite{rankin,wyner}, the exact value identity closes the fixed-dimensional exponent gap in \cite[Theorem~3.9]{jiang} to the sharp rate $g_* = \Theta_d(K^{-2/(d-1)})$ (Theorem~\ref{thm:scale}) and pins down the low-temperature cross-entropy exponent $-\frac{1}{t}\log L_t^* \to g_*$ (Theorem~\ref{thm:ce}).

Finally, even when optimal packings have rattlers and arbitrary HardMax optima fail to collapse or align, global minimizers of the actual positive-temperature cross-entropy behave far more rigidly. At every inverse temperature $t > 0$, every global minimizer exhibits exact within-class feature collapse (Theorem~\ref{thm:finitecollapse}). As $t \to \infty$, every global minimizer satisfies an explicit exponential alignment bound $a_{\max} = \max_i \norm{w_i - h_i} = O_{K,g_*}(t^{(K-2)/2} e^{-tg_*/2})$, so every accumulation point is unconditionally self-dual and Tammes-optimal without any rattler assumption (Theorem~\ref{thm:actual}). Rather than passing through the HardMax surrogate as in \cite[Lemma~3.1]{jiang}, the proof selectively replaces the most misaligned classes with their normalized midpoints and compares the exact positive-temperature cross-entropy directly.

\section{The two geometric problems}
\label{sec:setup}

Throughout the paper, fix integers $d \ge 2$, $K \ge 2$, and $n \ge 1$, and write $[m] = \{1,\dots,m\}$. In the balanced spherical unconstrained feature model, each class $k \in [K]$ has a unit classifier weight $w_k \in \Sph^{d-1}$ and $n$ unit features $h_{k,a} \in \Sph^{d-1}$, $a \in [n]$. Write $W = (w_k)_{k \in [K]}$ and $H = (h_{k,a})_{k \in [K], a \in [n]}$. The worst signed classification margin is
\begin{equation}\label{eq:margin}
 g(W,H) = \min_{k \in [K],\, a \in [n]} \min_{j \ne k} \ip{w_k - w_j}{h_{k,a}}.
\end{equation}
The HardMax objective of Jiang et al.~\cite[Eq.~(5)]{jiang} is $-g(W,H)$, so minimizing it is equivalent to maximizing \eqref{eq:margin}. Define
\[
 g_* = \max_{W,H} g(W,H), \qquad
 \delta(W) = \min_{k \in [K]} \dist\bigl(w_k, \conv\{w_j : j \ne k\}\bigr),
\]
where $\dist$ denotes Euclidean distance (not squared distance). A \emph{Softmax code} is a classifier configuration $W \in (\Sph^{d-1})^K$ maximizing $\delta(W)$.

For the spherical packing (Tammes) problem on $\Sph^{d-1}$, define
\[
 s_{d,K} = \min_{Z = (z_1,\dots,z_K) \in (\Sph^{d-1})^K} \max_{i \ne j} \ip{z_i}{z_j}, \qquad
 D_* = \max_{Z \in (\Sph^{d-1})^K} \min_{i \ne j} \norm{z_i - z_j}.
\]
Here $s_{d,K}$ is the minimum \emph{signed} off-diagonal coherence, related to the Tammes chord distance by $D_*^2 = 2(1 - s_{d,K})$ since every $z_i$ has unit norm. A \emph{Tammes code} is any configuration attaining $D_*$, equivalently $s_{d,K}$. Compactness of $(\Sph^{d-1})^K$ guarantees that $g_*$, $\max_W \delta(W)$, $s_{d,K}$, and $D_*$ are attained, and placing $K$ distinct points on an equatorial circle gives $s_{d,K} < 1$.

\begin{lemma}[Projection characterization of a fixed classifier]\label{lem:projection}
For every $W \in (\Sph^{d-1})^K$, $\max_H g(W,H) = \delta(W)$.
\end{lemma}
\begin{proof}
Fix a class $k$, and set $Q_k = \conv\{w_j : j \ne k\}$. Since $Q_k$ is compact and convex, there exists $p_k \in Q_k$ minimizing $\norm{w_k - p_k}$. For any unit vector $h \in \Sph^{d-1}$, expressing $p_k$ as a convex combination of $\{w_j : j \ne k\}$ gives
\[
 \min_{j \ne k} \ip{w_k - w_j}{h}
 \le \ip{w_k - p_k}{h}
 \le \norm{w_k - p_k}.
\]
If $p_k \ne w_k$, put $h = (w_k - p_k)/\norm{w_k - p_k}$. For every $q \in Q_k$ and $u \in [0,1]$, the point $p_k + u(q - p_k)$ lies in $Q_k$; differentiating $\norm{w_k - p_k - u(q - p_k)}^2$ at $u = 0^+$ yields the projection inequality $\ip{w_k - p_k}{q - p_k} \le 0$. Taking $q = w_j$ gives
\[
 \ip{w_k - w_j}{h}
 = \norm{w_k - p_k} + \ip{p_k - w_j}{h}
 \ge \norm{w_k - p_k}.
\]
If instead $p_k = w_k$, then $\norm{w_k - p_k} = 0$, and setting $h = w_k$ yields $\ip{w_k - w_j}{w_k} = 1 - \ip{w_j}{w_k} \ge 0$ for every $j \ne k$, attaining the upper bound $0$. Repeating the optimal choice $h$ for all $n$ samples of class $k$ achieves $\delta(W)$, and no feature assignment can exceed it.
\end{proof}

Lemma~\ref{lem:projection} recovers the convex-hull reformulation of \cite[Theorem~3.2]{jiang} while also covering duplicate weights ($p_k = w_k$). In particular, $g_* = \max_W \delta(W)$, and every Softmax code extends to a HardMax-optimal pair $(W,H)$.

\section{Exact value and contact rigidity}
\label{sec:value}

\begin{theorem}[Spherical packing controls the exact optimum]\label{thm:value}
For every $d \ge 2$, $K \ge 2$, and $n \ge 1$,
\begin{equation}\label{eq:value}
 \boxed{\quad \max_W \delta(W) = g_* = 1 - s_{d,K} = \tfrac{1}{2} D_*^2. \quad}
\end{equation}
Every Tammes code is a Softmax code and, when paired with the aligned features $h_{k,a} = w_k$, attains the global HardMax optimum.
\end{theorem}

The key ingredient is a dimension-preserving reduction from any positive-margin configuration to a spherical code on the same sphere $\Sph^{d-1}$.

\begin{lemma}[Normalized midpoint packing]\label{lem:mid}
Suppose $g(W,H) \ge g > 0$. Choose one sample $a_k \in [n]$ independently for each class $k \in [K]$, set $h_k = h_{k,a_k}$, and define
\[
 q_k = \norm{w_k + h_k}, \qquad z_k = \frac{w_k + h_k}{q_k}.
\]
Then $q_k \in (0, 2]$ for every $k$, and for all distinct indices $i \ne j$,
\begin{equation}\label{eq:strength}
 \norm{z_i - z_j}
 \ge \sqrt{2g}\left(\frac{1}{q_i} + \frac{1}{q_j}\right)
 \ge \sqrt{2g}.
\end{equation}
In particular, $\ip{z_i}{z_j} \le 1 - g$. Moreover, if $\norm{z_i - z_j}^2 = 2g$, then $w_i = h_i$ and $w_j = h_j$.
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=2.55,>=Stealth]
  \draw[thick,black!75] (0,0) circle (1);
  \fill[black!55] (0,0) circle (0.018) node[below,font=\scriptsize] {$0$};

  \coordinate (wi) at (62:1);
  \coordinate (wj) at (118:1);
  \coordinate (hi) at (4:1);
  \coordinate (hj) at (172:1);

  \coordinate (mi) at ($(wi)!0.5!(hi)$);
  \coordinate (mj) at ($(wj)!0.5!(hj)$);

  \coordinate (zi) at (33:1);
  \coordinate (zj) at (145:1);

  \draw[dashed,blue!65!black,->] (-1.18,0) -- (1.28,0) node[right,font=\small] {$e = (w_i-w_j)/D$};

  \draw[thin,black!60] (wj) -- (wi)
    node[midway,above=4pt,fill=white,inner sep=1.5pt,font=\scriptsize] {$D=\norm{w_i-w_j}$};

  \draw[thin,teal!70!black] (wi) -- (hi);
  \draw[thin,teal!70!black] (wj) -- (hj);

  \draw[thick,orange!85!black,->] (0,0) -- (zi);
  \draw[thick,orange!85!black,->] (0,0) -- (zj);

  \draw[thick,red!75!black] (zj) -- (zi)
    node[midway,below=3pt,fill=white,inner sep=1.5pt,font=\scriptsize] {$\norm{z_i-z_j}\ge\sqrt{2g}(q_i^{-1}+q_j^{-1})$};

  \draw[dotted,blue!55!black] (zi) -- (zi |- 0,0);
  \draw[dotted,blue!55!black] (zj) -- (zj |- 0,0);

  \fill[blue!70!black] (wi) circle (0.028) node[above right=1pt,font=\small] {$w_i$};
  \fill[blue!70!black] (wj) circle (0.028) node[above left=1pt,font=\small] {$w_j$};
  \fill[teal!70!black] (hi) circle (0.028) node[above right=1pt,font=\small] {$h_i$};
  \fill[teal!70!black] (hj) circle (0.028) node[above left=1pt,font=\small] {$h_j$};
  \fill[orange!85!black] (mi) circle (0.024);
  \fill[orange!85!black] (mj) circle (0.024);
  \draw[thin,orange!80!black] (mi) -- (0.58,-0.16) node[below,font=\scriptsize,fill=white,inner sep=1pt] {$\tfrac{1}{2}(w_i+h_i)$};
  \draw[thin,orange!80!black] (mj) -- (-0.58,-0.16) node[below,font=\scriptsize,fill=white,inner sep=1pt] {$\tfrac{1}{2}(w_j+h_j)$};
  \fill[red!75!black] (zi) circle (0.030) node[right=2pt,font=\small] {$z_i$};
  \fill[red!75!black] (zj) circle (0.030) node[left=2pt,font=\small] {$z_j$};
\end{tikzpicture}
\caption{Geometric mechanism of Lemma~\ref{lem:mid}. Projecting onto the unit direction $e = (w_i - w_j)/D$ shows that the unnormalized midpoints $\tfrac{1}{2}(w_i+h_i)$ and $\tfrac{1}{2}(w_j+h_j)$ have horizontal separation at least $D/2 + g/D \ge \sqrt{2g}$ (by AM--GM). Radially normalizing onto $\Sph^{d-1}$ divides by $q_i, q_j \le 2$, strictly inflating $\norm{z_i - z_j}$ whenever $h_i \ne w_i$ or $h_j \ne w_j$. Thus equality $\norm{z_i - z_j} = \sqrt{2g}$ forces $q_i = q_j = 2$, snapping both features onto their weights.}
\label{fig:midpoint}
\end{figure}

\begin{proof}
Since $g > 0$, all weights $w_i$ are distinct. Moreover $h_i \ne -w_i$, because $h_i = -w_i$ would give $\ip{w_i - w_j}{h_i} = -1 + \ip{w_j}{w_i} \le 0$. Thus $0 < q_i \le \norm{w_i} + \norm{h_i} = 2$ for every $i$.

Fix distinct indices $i, j$, and set $D = \norm{w_i - w_j} > 0$ and $e = (w_i - w_j)/D$ (Figure~\ref{fig:midpoint}). Since $\norm{w_i} = \norm{w_j} = 1$, it follows that $\ip{w_i - w_j}{w_i} = 1 - \ip{w_i}{w_j} = D^2/2$, so $\ip{e}{w_i} = D/2$ and symmetrically $\ip{e}{w_j} = -D/2$. The two directed margin inequalities $\ip{w_i - w_j}{h_i} \ge g$ and $\ip{w_j - w_i}{h_j} \ge g$ read
\[
 \ip{e}{h_i} \ge \frac{g}{D}, \qquad \ip{e}{h_j} \le -\frac{g}{D}.
\]
Adding the projections for $w$ and $h$ and dividing by $q_i, q_j$ yields
\[
 \ip{e}{z_i} \ge \frac{D/2 + g/D}{q_i}, \qquad \ip{e}{z_j} \le -\frac{D/2 + g/D}{q_j}.
\]
By Cauchy--Schwarz ($\norm{e} = 1$), the arithmetic--geometric mean inequality $D/2 + g/D \ge \sqrt{2g}$, and the bound $q_i, q_j \le 2$,
\[
 \norm{z_i - z_j}
 \ge \ip{e}{z_i - z_j}
 \ge \left(\frac{D}{2} + \frac{g}{D}\right)\left(\frac{1}{q_i} + \frac{1}{q_j}\right)
 \ge \sqrt{2g}\left(\frac{1}{q_i} + \frac{1}{q_j}\right)
 \ge \sqrt{2g},
\]
which proves \eqref{eq:strength}. Equivalently, $\ip{z_i}{z_j} = 1 - \tfrac{1}{2}\norm{z_i - z_j}^2 \le 1 - g$.

Finally, if $\norm{z_i - z_j} = \sqrt{2g}$, then $1/q_i + 1/q_j = 1$; since $1/q_i, 1/q_j \ge 1/2$, this forces $q_i = q_j = 2$. By the parallelogram law $\norm{w+h}^2 + \norm{w-h}^2 = 4$ for unit vectors, $q_i = 2$ implies $w_i = h_i$, and likewise $w_j = h_j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:value}]
Given any optimal Tammes code $W$, set $h_{k,a} = w_k$ for all $k,a$. Then
\[
 g(W,H) = \min_{k \ne j} (1 - \ip{w_j}{w_k}) = 1 - s_{d,K} > 0,
\]
establishing $g_* \ge 1 - s_{d,K}$. Conversely, for any configuration $(W,H)$ with $g(W,H) > 0$, Lemma~\ref{lem:mid} produces a spherical code $Z \in (\Sph^{d-1})^K$ with off-diagonal inner products at most $1 - g(W,H)$, so $s_{d,K} \le 1 - g(W,H)$, i.e., $g(W,H) \le 1 - s_{d,K}$. Configurations with $g(W,H) \le 0$ satisfy the same inequality trivially. Thus $g_* = 1 - s_{d,K} = \tfrac{1}{2}D_*^2$. Lemma~\ref{lem:projection} gives $\max_W \delta(W) = g_*$ and shows that every Tammes code maximizes $\delta(W)$.
\end{proof}

\begin{remark}
The midpoint map stays in the original dimension $d$, independent of $K$ and $n$. Unlike concatenating $(w_k, h_k)$ into $\R^{2d}$, radial normalization compares the HardMax and Tammes optima on the same sphere $\Sph^{d-1}$.
\end{remark}

The strengthened lower bound \eqref{eq:strength} also yields a quantitative stability version of contact rigidity for near-contact pairs, independent of whether the overall code has rattlers.

\begin{proposition}[Near-contact alignment estimate]\label{prop:local}
In the notation and hypotheses of Lemma~\ref{lem:mid}, for every pair $i \ne j$,
\[
 \max\bigl\{\norm{w_i - h_i}^2,\, \norm{w_j - h_j}^2\bigr\}
 \le \frac{4}{g}\bigl(\norm{z_i - z_j}^2 - 2g\bigr).
\]
In particular, if $g \ge g_* - \Delta > 0$ and $\norm{z_i - z_j}^2 \le 2g_* + \varepsilon$, then both squared deviations are at most $4(2\Delta + \varepsilon)/(g_* - \Delta)$.
\end{proposition}
\begin{proof}
Set $D_z = \norm{z_i - z_j} \ge \sqrt{2g}$ and $u = D_z/\sqrt{2g} - 1 \ge 0$. From \eqref{eq:strength} and $q_j \le 2$, it follows that $1/q_i \le D_z/\sqrt{2g} - 1/2 = 1/2 + u$, so $q_i \ge 2/(1+2u)$. Using the parallelogram identity $\norm{w_i - h_i}^2 = 4 - q_i^2$ and the elementary inequality $1 - (1+x)^{-2} = (2x+x^2)/(1+x)^2 \le 2x$ for $x \ge 0$ gives
\[
 \norm{w_i - h_i}^2
 = 4 - q_i^2
 \le 4\left(1 - \frac{1}{(1+2u)^2}\right)
 \le 16u.
\]
Since $D_z \ge \sqrt{2g}$,
\[
 u = \frac{D_z^2 - 2g}{\sqrt{2g}(D_z + \sqrt{2g})}
 \le \frac{D_z^2 - 2g}{4g},
\]
giving the bound for $i$, and symmetry gives it for $j$. Substituting $g \ge g_* - \Delta$ and $D_z^2 \le 2g_* + \varepsilon$ yields the second claim.
\end{proof}

\section{Rattlers, self-duality, and optimizer sets}
\label{sec:rattlers}

In the spherical contact-graph terminology of the Tammes literature (see, e.g., Musin and Tarasov \cite{musin} and \cite{jiang,alcala}), a \emph{Tammes rattler} of an optimal code $Z$ is an isolated vertex of its contact graph: an index $i$ with $\norm{z_i - z_j} > D_*$ for every $j \ne i$. (This is a distance condition, distinct from mechanical rigidity or infinitesimal flexibility.) By contrast, a \emph{Softmax rattler} in \cite{jiang} is an index $k$ whose convex-hull distance exceeds $\delta(W)$. Contact rigidity shows that only Tammes rattlers govern universal self-duality of HardMax optima.

\begin{theorem}[Exact criterion for universal HardMax self-duality]\label{thm:rattler}
For fixed $d \ge 2$, $K \ge 2$, and $n \ge 1$, the following are equivalent:
\begin{enumerate}
 \item[(i)] Every global HardMax optimizer $(W,H)$ satisfies $h_{k,a} = w_k$ for all $k \in [K]$ and $a \in [n]$.
 \item[(ii)] Every optimal Tammes code of size $K$ in $\Sph^{d-1}$ is free of Tammes rattlers.
\end{enumerate}
When $n \ge 2$, these conditions are also equivalent to universal within-class collapse: every global HardMax optimizer satisfies $h_{k,a} = h_{k,b}$ for all $k \in [K]$ and $a,b \in [n]$.
\end{theorem}
\begin{proof}
Assume (ii), and let $(W,H)$ be any global HardMax optimizer. For any choice of one feature $h_{k,a_k}$ per class, Lemma~\ref{lem:mid} and Theorem~\ref{thm:value} produce a spherical code $Z$ with minimum pairwise distance at least $\sqrt{2g_*} = D_*$, hence an optimal Tammes code. By (ii), every $z_k$ has a contact neighbor $z_j$ with $\norm{z_k - z_j} = D_* = \sqrt{2g_*}$, so the equality clause of Lemma~\ref{lem:mid} forces $h_{k,a_k} = w_k$. Because each feature $h_{k,a}$ can be included in such a selection, $h_{k,a} = w_k$ for all $k,a$, proving (i) and within-class collapse.

Conversely, suppose an optimal Tammes code $W$ has a Tammes rattler $k$. By Theorem~\ref{thm:value}, the aligned configuration $(W,H)$ with $h_{j,a} = w_j$ is HardMax-optimal. For class $k$, every competitor constraint is strictly slack:
\[
 \ip{w_k - w_j}{w_k} = 1 - \ip{w_j}{w_k} > g_* \qquad (j \ne k).
\]
Since $d \ge 2$ and there are finitely many competitors, one may replace a single feature $h_{k,1}$ by a nearby unit vector $h' \ne w_k$ on $\Sph^{d-1}$ while keeping $\ip{w_k - w_j}{h'} > g_*$ for all $j \ne k$. The perturbed configuration remains HardMax-optimal, violating (i). If $n \ge 2$, leaving $h_{k,2} = w_k$ unchanged also violates within-class collapse.
\end{proof}

Theorem~\ref{thm:rattler} sharpens \cite[Theorem~3.7]{jiang} by dropping both its Softmax-rattler hypothesis and its assumption that the Softmax and Tammes optimizer sets coincide. It also shows how close the two optimizer sets must be in general.

\begin{corollary}[Optimizer-set equality with at most one rattler]\label{cor:sets}
If every optimal Tammes code of size $K$ in $\Sph^{d-1}$ has at most one Tammes rattler, then the sets of Softmax codes and Tammes codes coincide.
\end{corollary}
\begin{proof}
Every Tammes code is a Softmax code by Theorem~\ref{thm:value}. Conversely, let $W$ be a Softmax code, choose features $H$ attaining $g(W,H) = \delta(W) = g_*$ via Lemma~\ref{lem:projection}, and pick one feature $h_k$ per class. The normalized midpoint code $Z$ is Tammes-optimal. By Lemma~\ref{lem:mid}, every nonrattler index $i$ of $Z$ satisfies $h_i = w_i$. Given any pair $i \ne j$, at least one endpoint---say $i$---is not a rattler, so its directed margin gives
\[
 1 - \ip{w_i}{w_j} = \ip{w_i - w_j}{h_i} \ge g_*,
\]
and hence $\norm{w_i - w_j}^2 = 2(1 - \ip{w_i}{w_j}) \ge 2g_* = D_*^2$. Therefore $W$ is a Tammes code.
\end{proof}

The same argument pinpoints the exact obstruction to the full optimizer-set conjecture of \cite{jiang}: if a Softmax code $W$ fails to be Tammes-optimal, every pair of weights $(w_i, w_j)$ with $\norm{w_i - w_j} < D_*$ must correspond to two \emph{distinct} rattlers in every midpoint code formed from an optimal feature assignment. Geometrically, both features $h_i$ and $h_j$ must lean away from $w_i$ and $w_j$ without breaking contact elsewhere, allowing $w_i$ and $w_j$ to sit closer than $D_*$ while keeping their normalized midpoints at least $D_*$ apart. Whether such interacting-rattler Softmax codes actually occur for some $(d,K)$ remains open. Meanwhile, the known equivalence results on the circle, in the simplex regime \cite[Theorems~3.3, 3.8]{jiang}, and in the orthoplex regime \cite[Theorems~2, 5]{alcala} fit directly into Theorem~\ref{thm:rattler} and Corollary~\ref{cor:sets}, without needing a classification of optimal spherical codes to equate the optimal values.

\section{Margin scaling in the many-class regime}
\label{sec:scaling}

Theorem~\ref{thm:value} translates classical spherical packing and covering estimates \cite{rankin,wyner} directly into sharp bounds on the optimal margin $g_*$. Set
\[
 A_d = \frac{\Gamma(d/2)}{\sqrt{\pi}\,\Gamma((d-1)/2)}, \qquad
 B_d = \frac{\Gamma(d/2)}{2\sqrt{\pi}\,\Gamma((d+1)/2)}.
\]
The normalized surface area (fraction of the total $(d-1)$-dimensional area of $\Sph^{d-1}$) of a spherical cap of angular radius $u \in [0,\pi]$ is
\[
 A_d \int_0^u \sin^{d-2}(\theta)\,d\theta,
\]
which for $d = 2$ reduces directly to $A_2 u = u/\pi$.

\begin{theorem}[Sharp fixed-dimensional margin rate]\label{thm:scale}
For every $d \ge 2$ and $K \ge 2$,
\[
 \frac{2}{\pi^2}\min\!\left\{\frac{\pi^2}{4},\, \left(\frac{d-1}{A_d K}\right)^{2/(d-1)}\right\}
 \le g_*
 \le \min\!\left\{2,\, 2\left(\frac{1}{B_d K}\right)^{2/(d-1)}\right\}.
\]
In particular, for each fixed $d \ge 2$, the optimal margin satisfies $g_* = \Theta_d(K^{-2/(d-1)})$ as $K \to \infty$.
\end{theorem}
\begin{proof}
For the upper bound, let $\theta_* \in (0,\pi]$ be the minimum angular separation of an optimal Tammes code, so that $\theta_*/2 \in (0,\pi/2]$ and $D_* = 2\sin(\theta_*/2)$. The $K$ spherical caps of angular radius $\theta_*/2$ centered at the code points have pairwise disjoint interiors, and their boundaries have zero surface measure. Because $\theta_*/2 \le \pi/2$, the orthogonal projection of each cap onto the hyperplane perpendicular to its pole maps the cap bijectively onto a $(d-1)$-dimensional Euclidean disk of radius $\sin(\theta_*/2) = D_*/2$. Since orthogonal projection cannot increase $(d-1)$-dimensional area, the normalized surface area of each cap is at least
\[
 \frac{\pi^{(d-1)/2}/\Gamma((d+1)/2)}{2\pi^{d/2}/\Gamma(d/2)} \left(\frac{D_*}{2}\right)^{d-1}
 = B_d\left(\frac{D_*}{2}\right)^{d-1}.
\]
Summing over the $K$ disjoint cap interiors gives $K B_d (D_*/2)^{d-1} \le 1$, and Theorem~\ref{thm:value} ($g_* = D_*^2/2 \le 2$) yields the claimed upper bound.

For the lower bound, set
\[
 u = \min\!\left\{\frac{\pi}{2},\, \left(\frac{d-1}{A_d K}\right)^{1/(d-1)}\right\}.
\]
Using $\sin\theta \le \theta$ on $[0,u]$, the normalized area of a closed cap of angular radius $u$ satisfies
\[
 A_d \int_0^u \sin^{d-2}(\theta)\,d\theta
 \le A_d \int_0^u \theta^{d-2}\,d\theta
 = \frac{A_d u^{d-1}}{d-1} \le \frac{1}{K}.
\]
Picking points greedily so that each new point lies outside the closed caps of radius $u$ around the previously chosen points succeeds up to $K$ points, because at step $m < K$ the excluded area fraction is at most $m/K < 1$. The resulting $K$ points have angular separation at least $u$, hence chord distance at least $2\sin(u/2) \ge 2u/\pi$ by concavity of sine on $[0,\pi/2]$. Applying $g_* = D_*^2/2$ completes the proof.
\end{proof}

Theorem~\ref{thm:scale} tightens the $O_d(K^{-1/(d-1)})$ upper bound of \cite[Theorem~3.9]{jiang} to match their $\Omega_d(K^{-2/(d-1)})$ lower bound. Equivalently, by Theorem~\ref{thm:value}, for any target uniform margin $0 < g < 2$, the maximum number of classes realizable in dimension $d$ equals the exact spherical-code capacity at signed coherence $1 - g$, and the minimum feasible dimension for $K$ classes at margin $g$ equals the minimum spherical-code dimension at coherence $1 - g$. In high dimension or for concrete small $(d,K)$, sharper packing estimates and tabulated spherical-code bounds such as Cohn's archive \cite{cohn} transfer immediately without loss.

\section{Cross-entropy loss exponent and approximate minimizers}
\label{sec:ce}

Let $t = 1/\tau > 0$ denote inverse temperature. Up to the constant factor $1/(Kn)$, the spherical unconstrained cross-entropy loss of \cite[Eq.~(2)]{jiang} is
\begin{equation}\label{eq:ce}
 \Loss_t(W,H) = \sum_{k=1}^K \sum_{a=1}^n \log\!\left(1 + \sum_{j \ne k} e^{-t\ip{w_k - w_j}{h_{k,a}}}\right).
\end{equation}
Let $L_t^* = \min_{W,H} \Loss_t(W,H)$, which exists by compactness of $(\Sph^{d-1})^{K + Kn}$.

\begin{theorem}[Exact global loss exponent and near-optimal margin]\label{thm:ce}
For every $t > 0$,
\begin{equation}\label{eq:rate}
 \tfrac{1}{2} e^{-tg_*} \le L_t^* \le nK(K-1)e^{-tg_*}.
\end{equation}
Consequently,
\[
 \lim_{t \to \infty} -\frac{1}{t}\log L_t^* = g_* = 1 - s_{d,K}.
\]
Moreover, if $C \ge 1$ and $(W,H)$ satisfies
\[
 \Loss_t(W,H) \le C L_t^* \qquad \text{and} \qquad CnK(K-1)e^{-tg_*} < \log 2,
\]
then $g = g(W,H)$ is strictly positive and obeys
\begin{equation}\label{eq:gap}
 0 \le g_* - g \le \frac{\log(2CnK(K-1))}{t}.
\end{equation}
\end{theorem}
\begin{proof}
Evaluating \eqref{eq:ce} on an aligned Tammes code from Theorem~\ref{thm:value} (where every directed margin is at least $g_*$) and applying $\log(1+x) \le x$ gives the upper bound in \eqref{eq:rate}. Conversely, every configuration $(W,H)$ has a worst margin $g \le g_*$ achieved by some triple $(k,a,j)$ with $j \ne k$. Since every other term in \eqref{eq:ce} is nonnegative,
\[
 \Loss_t(W,H) \ge \log(1 + e^{-tg}) \ge \log(1 + e^{-tg_*}) \ge \tfrac{1}{2}e^{-tg_*},
\]
where the last step uses $0 < e^{-tg_*} \le 1$ and $\log(1+x) \ge x/2$ on $[0,1]$. Taking logarithms in \eqref{eq:rate} and sending $t \to \infty$ gives the limit.

Under the upper-loss hypothesis, a nonpositive margin $g \le 0$ would force $\Loss_t(W,H) \ge \log(1 + e^0) = \log 2$, contradicting $\Loss_t(W,H) \le C L_t^* \le CnK(K-1)e^{-tg_*} < \log 2$. Hence $g > 0$, so $e^{-tg} < 1$ and $\tfrac{1}{2}e^{-tg} \le \log(1 + e^{-tg}) \le \Loss_t(W,H) \le CnK(K-1)e^{-tg_*}$. Rearranging gives $e^{t(g_* - g)} \le 2CnK(K-1)$, which is \eqref{eq:gap}.
\end{proof}

Theorem~\ref{thm:ce} makes explicit the exponential rate underlying the HardMax limit \cite[Lemma~3.1]{jiang}. For \emph{approximate} minimizers whose loss stays within a bounded factor of $L_t^*$, rattle-freeness yields low-temperature alignment directly by compactness.

\begin{corollary}[Low-temperature alignment for bounded-ratio minimizers]\label{cor:lowtemp}
Assume every optimal Tammes code of size $K$ in $\Sph^{d-1}$ is rattle-free. For any sequence $t_\ell \to \infty$ and configurations $(W^{(\ell)}, H^{(\ell)})$ satisfying $\Loss_{t_\ell}(W^{(\ell)}, H^{(\ell)}) \le C_\ell L_{t_\ell}^*$ with $\sup_\ell C_\ell < \infty$, the maximum feature--weight discrepancy $\max_{k,a}\norm{w_k^{(\ell)} - h_{k,a}^{(\ell)}}$ tends to $0$, and every accumulation point has a Tammes-optimal classifier.
\end{corollary}
\begin{proof}
For all sufficiently large $\ell$, the hypotheses of Theorem~\ref{thm:ce} hold, so $g(W^{(\ell)}, H^{(\ell)}) \to g_*$. By continuity, every convergent subsequence approaches a HardMax-optimal pair $(W,H)$. Theorem~\ref{thm:rattler} forces $h_{k,a} = w_k$ for all $k,a$, and Theorem~\ref{thm:value} then identifies $W$ as a Tammes code. Compactness of $(\Sph^{d-1})^{K+Kn}$ therefore implies that the maximum feature--weight distance converges to $0$.
\end{proof}

Corollary~\ref{cor:lowtemp} requires rattle-freeness because an approximate sequence with bounded multiplicative slack can converge to any HardMax optimum, including a misaligned one supported on a rattler. In Sections~\ref{sec:collapse} and~\ref{sec:actual}, I show that \emph{exact} global minimizers of $\Loss_t$ escape this limitation entirely.

\section{Within-class collapse at every finite temperature}
\label{sec:collapse}

Whereas a HardMax rattler leaves a whole spherical neighborhood of optimal features for its class, the positive-temperature cross-entropy loss retains a strictly negative directional derivative toward $w_k$ at every point of the closed unit ball.

\begin{theorem}[Finite-temperature feature uniqueness]\label{thm:finitecollapse}
For every $d \ge 2$, $K \ge 2$, $n \ge 1$, and $t > 0$, every global minimizer of \eqref{eq:ce} has identical features within each class ($h_{k,a} = h_{k,b}$ for all $k,a,b$). More generally, for any fixed classifier $W$ containing at least two distinct weights, each class has a unique unit-vector feature minimizing its cross-entropy loss.
\end{theorem}
\begin{proof}
Fix a classifier $W \in (\Sph^{d-1})^K$ with at least two distinct weights, and fix a class $k$. Consider the single-feature loss on the closed Euclidean unit ball $B^d = \{h \in \R^d : \norm{h} \le 1\}$:
\[
 f_k(h) = \log\!\left(\sum_{j=1}^K e^{t\ip{w_j}{h}}\right) - t\ip{w_k}{h}.
\]
The log-sum-exp function is convex, so $f_k$ is convex and continuous on the compact ball $B^d$ and attains its minimum there. Setting $p_j(h) = e^{t\ip{w_j}{h}}/\sum_{i=1}^K e^{t\ip{w_i}{h}} > 0$, differentiation yields
\[
 \ip{\nabla f_k(h)}{w_k}
 = t\!\left(\sum_{j=1}^K p_j(h)\ip{w_j}{w_k} - 1\right) < 0.
\]
The inequality is strict because $\ip{w_j}{w_k} \le 1$ for all $j$, with strict inequality for at least one $j$ since $W$ has at least two distinct unit weights. Consequently, no interior point of $B^d$ can minimize $f_k$: moving slightly in direction $w_k$ stays inside $B^d$ and strictly lowers $f_k$. Every ball minimizer therefore lies on $\Sph^{d-1}$.

If two distinct points $h_1, h_2 \in \Sph^{d-1}$ minimized $f_k$ on $B^d$, convexity would make their midpoint $\tfrac{1}{2}(h_1 + h_2)$ a minimizer as well. Yet $\norm{\tfrac{1}{2}(h_1 + h_2)} < 1$, contradicting the absence of interior minimizers. Hence $f_k$ has a unique minimizer on $B^d$, which lies on $\Sph^{d-1}$ and is therefore its unique minimizer on $\Sph^{d-1}$.

Now let $(W,H)$ globally minimize \eqref{eq:ce}. If all weights in $W$ were equal, then $\Loss_t(W,H) = nK\log K$. Taking instead any configuration of $K$ distinct unit weights with aligned features $h_{k,a} = w_k$ gives strictly positive directed margins $\ip{w_k - w_j}{w_k} = 1 - \ip{w_j}{w_k} > 0$ for every $j \ne k$, hence $e^{-t\ip{w_k-w_j}{w_k}} < 1$ and $\Loss_t < nK\log K$ for every $t > 0$. Thus $W$ contains at least two distinct weights. Conditional on $W$, the $n$ features of class $k$ minimize $f_k$ independently, so by uniqueness they must coincide.
\end{proof}

By continuity, every accumulation point of global finite-temperature minimizers retains within-class collapse, even in dimensions and class counts where HardMax optima need not.

\section{Unconditional low-temperature self-duality of cross-entropy}
\label{sec:actual}

Theorem~\ref{thm:rattler} leaves open whether global minimizers of the actual cross-entropy \eqref{eq:ce} can drift toward a misaligned HardMax optimum supported on rattlers as $t \to \infty$. I now prove that they cannot: every accumulation point is aligned and Tammes-optimal, with an explicit exponential alignment rate at fixed $d$ and $K$.

By Theorem~\ref{thm:finitecollapse}, at every global minimizer $(W,H)$ of \eqref{eq:ce} all samples of class $i$ share a common unit feature $h_i \in \Sph^{d-1}$. Dividing $\Loss_t$ by $n$ yields the equivalent one-feature objective
\[
 F_t(W,h) = \sum_{i=1}^K \log\!\left(1 + \sum_{j \ne i} e^{-t m_{ij}}\right),
 \qquad m_{ij} = \ip{w_i - w_j}{h_i},
 \qquad g = \min_{i \ne j} m_{ij}.
\]
Because any one-feature competitor $(W', h')$ can be replicated $n$ times across samples, the induced pair $(W,h)$ globally minimizes $F_t$. For sufficiently large $t$, Theorem~\ref{thm:ce} (with $n=1$) guarantees $g > 0$.

\begin{theorem}[Unconditional low-temperature self-duality]\label{thm:actual}
Fix $d \ge 2$, $K \ge 2$, and $n \ge 1$. Let $(W,H)$ be any global minimizer of \eqref{eq:ce} at inverse temperature $t > 0$ whose minimum margin $g$ is positive, and define
\[
 a_i = \norm{w_i - h_i}, \quad
 a_{\max} = \max_{i \in [K]} a_i, \quad
 \rho = \max_{i \in [K]} \sum_{j \ne i} e^{-t m_{ij}}, \quad
 \beta = \min\!\left\{\frac{g}{16},\, \sqrt{\frac{g}{64t}}\right\}.
\]
Then
\begin{equation}\label{eq:actualbound}
 \boxed{\quad a_{\max} \le \beta^{-(K-1)} \sqrt{\frac{128\log(1+\rho)}{tg}}. \quad}
\end{equation}
In particular, as $t \to \infty$, uniformly over all global minimizers at inverse temperature $t$,
\begin{equation}\label{eq:actualrate}
 a_{\max} = O_{K,g_*}\!\left(t^{(K-2)/2} e^{-tg_*/2}\right).
\end{equation}
Consequently, without any rattler assumption, every accumulation point of global minimizers as $t \to \infty$ satisfies $h_{i,a} = w_i$ for all $i,a$ and has a Tammes-optimal classifier $W$.
\end{theorem}

\paragraph{Proof strategy.}
Why not simply replace \emph{all} $K$ class pairs $(w_i, h_i)$ simultaneously by their aligned normalized midpoints $z_i = (w_i + h_i)/\norm{w_i + h_i}$? Replacing both endpoints of a pair $(i,j)$ indeed contracts its exponential mass $e^{-t m_{ij}} + e^{-t m_{ji}}$ by $\exp(-\tfrac{tg}{16}(a_i^2 + a_j^2))$ (Lemma~\ref{lem:tworepl}). However, if some classes are already nearly aligned ($a_i \approx 0$) while a single rattler class is badly misaligned, replacing all classes perturbs pairs with $a_i = a_j = 0$ by zero factor, diluting the global ratio of new to old affected exponential mass in the row-logarithm comparison (Lemma~\ref{lem:row}).

To guarantee a uniform exponential contraction on \emph{every} affected pair, sort the deviations $a_{(1)} \ge a_{(2)} \ge \dots \ge a_{(K)} \ge a_{(K+1)} = 0$ and cut at the first index $\ell \in [K]$ where $a_{(\ell+1)} \le \beta a_{(\ell)}$ (Figure~\ref{fig:gap}). Replacing only the top $\ell$ classes $S$ splits unordered pairs into three clean regimes: pairs inside $S^c$ are untouched; pairs inside $S$ enjoy strong contraction via Lemma~\ref{lem:tworepl}; and mixed pairs $(i,j) \in S \times S^c$ satisfy $a_j \le \beta a_i$, which makes the unreplaced class $j$ negligible enough that aligning $i$ alone still contracts the pair mass exponentially (Lemma~\ref{lem:onerepl}). Specifically, the branch $\beta \le g/16$ keeps the mean-margin gain positive against the cross-term $-\ip{v_i}{v_j}$, while $\beta \le \sqrt{g/(64t)}$ keeps the $\cosh(tb')$ asymmetry penalty below half of that gain. Since the cut loses at most a factor $\beta^{K-1}$ relative to $a_{\max}$, comparing $F_t^{\mathrm{new}} \ge F_t^{\mathrm{old}}$ forces \eqref{eq:actualbound}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,>=Stealth]
  \draw[->] (0,0) -- (10.6,0) node[right,font=\small] {sorted class rank};
  \draw[->] (0,0) -- (0,3.2) node[above,font=\small] {deviation $a_{(k)}$};

  \fill[blue!22,draw=blue!65!black,thick] (0.55,0) rectangle (1.35,2.75);
  \fill[blue!22,draw=blue!65!black,thick] (1.75,0) rectangle (2.55,2.30);
  \fill[blue!22,draw=blue!65!black,thick] (2.95,0) rectangle (3.75,1.88);

  \draw[dashed,red!75!black,thick] (4.35,-0.15) -- (4.35,3.05);
  \node[red!75!black,font=\footnotesize,above] at (4.35,3.05) {first gap $a_{(\ell+1)} \le \beta a_{(\ell)}$};

  \fill[black!10,draw=black!55,thick] (4.95,0) rectangle (5.75,0.48);
  \fill[black!10,draw=black!55,thick] (6.15,0) rectangle (6.95,0.30);
  \fill[black!10,draw=black!55,thick] (7.35,0) rectangle (8.15,0.14);
  \fill[black!55] (9.35,0.03) circle (0.045);

  \node[below,font=\scriptsize] at (0.95,-0.06) {$a_{(1)}=a_{\max}$};
  \node[below,font=\scriptsize] at (2.15,-0.06) {$a_{(2)}$};
  \node[below,font=\scriptsize] at (3.35,-0.06) {$a_{(\ell)}$};
  \node[below,font=\scriptsize] at (5.35,-0.06) {$a_{(\ell+1)}$};
  \node[below,font=\scriptsize] at (6.55,-0.06) {$\cdots$};
  \node[below,font=\scriptsize] at (7.75,-0.06) {$a_{(K)}$};
  \node[below,font=\scriptsize] at (9.35,-0.06) {$a_{(K+1)}=0$};

  \draw[decorate,decoration={brace,amplitude=5pt,mirror},blue!70!black,thick]
    (0.50,-0.55) -- (3.80,-0.55) node[midway,below=6pt,font=\footnotesize,align=center]
    {replaced set $S$ ($\ell$ classes)\\$a_i \ge a_{(\ell)} \ge \beta^{K-1} a_{\max}$};
  \draw[decorate,decoration={brace,amplitude=5pt,mirror},black!70,thick]
    (4.90,-0.55) -- (8.20,-0.55) node[midway,below=6pt,font=\footnotesize,align=center]
    {untouched set $S^c$\\$a_j \le \beta a_{(\ell)} \le \beta a_i$};

  \node[draw=black!35,rounded corners=2pt,fill=black!2,anchor=north west,
        font=\scriptsize,align=left,inner sep=5pt] at (5.15,2.80) {%
    \textbf{Pair $(i,j)$ regimes:}\\[2pt]
    $\bullet\ i,j \in S$: Lem.~\ref{lem:tworepl} contracts by $e^{-tga_{(\ell)}^2/8}$\\
    $\bullet\ i \in S,\, j \in S^c$: Lem.~\ref{lem:onerepl} contracts by $e^{-tga_{(\ell)}^2/128}$\\
    $\bullet\ i,j \in S^c$: unchanged (outside $A,B$ in Lem.~\ref{lem:row})};
\end{tikzpicture}
\caption{Selective midpoint replacement in the proof of Theorem~\ref{thm:actual}. Cutting the sorted misalignments at the first multiplicative drop $a_{(\ell+1)} \le \beta a_{(\ell)}$ isolates a nonempty replaced subset $S$ whose elements all have deviation at least $\beta^{K-1} a_{\max}$, while every unreplaced class $j \in S^c$ has $a_j \le \beta a_i$ for all $i \in S$. Every affected pair therefore contracts by at least $\exp(-tg a_{(\ell)}^2/128)$.}
\label{fig:gap}
\end{figure}

To carry out this plan, reuse the normalized midpoint $z_i$ from Lemma~\ref{lem:mid} and write its half-norm and orthogonal discrepancy as
\[
 r_i = \frac{\norm{w_i + h_i}}{2} = \frac{q_i}{2}, \qquad
 z_i = \frac{w_i + h_i}{2 r_i}, \qquad
 v_i = \frac{w_i - h_i}{2}.
\]
Then $w_i = r_i z_i + v_i$, $h_i = r_i z_i - v_i$, $z_i \perp v_i$, and $r_i^2 + \norm{v_i}^2 = 1$ with $\norm{v_i} = a_i/2$. Since $g > 0$, every $r_i$ lies in $(0, 1]$. Moreover, for any rival $j \ne i$,
\[
 g \le \tfrac{1}{2}\norm{w_i - w_j}^2 + m_{ij}
 = \ip{w_i - w_j}{w_i + h_i}
 \le \norm{w_i - w_j}\norm{w_i + h_i}
 \le 2 \cdot (2 r_i) = 4 r_i,
\]
so $r_i \ge g/4$. From $1 - r_i^2 = \norm{v_i}^2 = a_i^2/4$ and $r_i \le 1$, it also follows that
\begin{equation}\label{eq:rslack}
 1 - r_i = \frac{a_i^2}{4(1+r_i)} \ge \frac{a_i^2}{8}.
\end{equation}
Replacing class $i$ means setting both its weight and its feature to $z_i \in \Sph^{d-1}$.

\begin{lemma}[Pair comparison under two replacements]\label{lem:tworepl}
Suppose $g > 0$. For distinct classes $i,j$, set $m = (m_{ij} + m_{ji})/2$. If both classes $i$ and $j$ are replaced by their normalized midpoints $z_i, z_j$, the two new directed margins both equal $m_{\mathrm{mid}} = 1 - \ip{z_i}{z_j}$ and satisfy
\[
 m_{\mathrm{mid}} \ge m + \frac{g}{16}(a_i^2 + a_j^2).
\]
Consequently,
\[
 2 e^{-t m_{\mathrm{mid}}}
 \le \bigl(e^{-t m_{ij}} + e^{-t m_{ji}}\bigr)
     \exp\!\left(-\frac{tg}{16}(a_i^2 + a_j^2)\right).
\]
\end{lemma}
\begin{proof}
Set $D = \norm{w_i - w_j} > 0$, $e = (w_i - w_j)/D$, $S = r_i^{-1} + r_j^{-1} \ge 2$, and $M = m_{ij}/r_i + m_{ji}/r_j > 0$. As in the proof of Lemma~\ref{lem:mid}, projecting $z_i = (w_i + h_i)/(2r_i)$ and $z_j = (w_j + h_j)/(2r_j)$ onto $e$ gives
\[
 \ip{e}{z_i} = \frac{D}{4r_i} + \frac{m_{ij}}{2Dr_i}, \qquad
 \ip{e}{z_j} = -\frac{D}{4r_j} - \frac{m_{ji}}{2Dr_j}.
\]
Subtracting and applying Cauchy--Schwarz and AM--GM yields
\[
 \norm{z_i - z_j} \ge \frac{DS}{4} + \frac{M}{2D}, \qquad
 m_{\mathrm{mid}} = \frac{\norm{z_i - z_j}^2}{2} \ge \frac{SM}{4}.
\]
Because $S \ge 2$ and $m_{ij}, m_{ji} \ge g > 0$ while $r_i^{-1}, r_j^{-1} \ge 1$,
\[
 \frac{SM}{4} - m
 \ge \frac{M}{2} - m
 = \frac{1}{2}\Bigl(m_{ij}(r_i^{-1} - 1) + m_{ji}(r_j^{-1} - 1)\Bigr)
 \ge \frac{g}{2}(S - 2).
\]
Since $r_k^{-1} - 1 = (1 - r_k)/r_k \ge 1 - r_k$, inequality \eqref{eq:rslack} implies $S - 2 \ge (a_i^2 + a_j^2)/8$, proving the margin lower bound. Finally, AM--GM gives $e^{-t m_{ij}} + e^{-t m_{ji}} \ge 2 e^{-t m}$, yielding the exponential bound.
\end{proof}

\begin{lemma}[Pair comparison under one replacement]\label{lem:onerepl}
Suppose $g > 0$ and $a_j \le \beta a_i$, with $\beta$ as in Theorem~\ref{thm:actual}. If class $i$ is replaced by $z_i$ while class $j$ is left unchanged, the two new directed margins $m'_{ij}, m'_{ji}$ satisfy
\[
 e^{-t m'_{ij}} + e^{-t m'_{ji}}
 \le \bigl(e^{-t m_{ij}} + e^{-t m_{ji}}\bigr)
     \exp\!\left(-\frac{tg a_i^2}{128}\right).
\]
\end{lemma}
\begin{proof}
Write $c = \ip{z_i}{z_j} \in [-1,1]$. Substituting $w_k = r_k z_k + v_k$ and $h_k = r_k z_k - v_k$ (with $z_k \perp v_k$ and $\norm{v_k}^2 = 1 - r_k^2$) gives $\ip{w_k}{h_k} = r_k^2 - \norm{v_k}^2 = 2r_k^2 - 1$ and
\[
 \ip{w_j}{h_i} + \ip{w_i}{h_j}
 = \ip{r_j z_j + v_j}{r_i z_i - v_i} + \ip{r_i z_i + v_i}{r_j z_j - v_j}
 = 2 r_i r_j c - 2 \ip{v_i}{v_j},
\]
since the cross terms linear in $v_i, v_j$ cancel in the sum. Averaging $m_{ij} = \ip{w_i}{h_i} - \ip{w_j}{h_i}$ and $m_{ji} = \ip{w_j}{h_j} - \ip{w_i}{h_j}$ gives the old mean margin $m$, and setting $r_i = 1, v_i = 0$ gives the new mean margin $m'$:
\[
 m = r_i^2 + r_j^2 - 1 - r_i r_j c + \ip{v_i}{v_j}, \qquad
 m' = r_j^2 - r_j c.
\]
Using $r_j c \le 1$, $\norm{v_k} = a_k/2$, $1 - r_i \ge a_i^2/8$ from \eqref{eq:rslack}, $r_i \ge g/4$, and $a_j \le (g/16) a_i$, the mean-margin gain satisfies
\begin{align*}
 m' - m
 &= (1 - r_i)(1 + r_i - r_j c) - \ip{v_i}{v_j} \\
 &\ge (1 - r_i) r_i - \frac{a_i a_j}{4}
 \ge \frac{g a_i^2}{32} - \frac{a_i a_j}{4}
 \ge \frac{g a_i^2}{64}.
\end{align*}

After replacing class $i$, the individual directed margins are $m'_{ij} = 1 - r_j c - \ip{z_i}{v_j}$ and $m'_{ji} = 2r_j^2 - 1 - r_j c + \ip{z_i}{v_j}$. Their signed half-difference $b' = (m'_{ij} - m'_{ji})/2$ therefore equals
\[
 b' = 1 - r_j^2 - \ip{z_i}{v_j} = \frac{a_j^2}{4} - \ip{z_i}{v_j}.
\]
Because $a_j \le 2$ and $\norm{v_j} = a_j/2$, this gives $|b'| \le a_j^2/4 + a_j/2 \le a_j$. Integrating $|\tanh x| \le |x|$ from $0$ yields $\log\cosh x \le x^2/2$ for every $x \in \R$; hence, using $a_j \le \sqrt{g/(64t)}\,a_i$,
\[
 \log\cosh(t b') \le \frac{t^2 a_j^2}{2} \le \frac{tg a_i^2}{128}.
\]
Writing $m'_{ij} = m' + b'$ and $m'_{ji} = m' - b'$, the new pair exponential mass is $e^{-t m'_{ij}} + e^{-t m'_{ji}} = 2 e^{-t m'} \cosh(t b')$, whereas the old pair mass satisfies $e^{-t m_{ij}} + e^{-t m_{ji}} \ge 2 e^{-t m}$. Combining the mean gain $t(m'-m) \ge tg a_i^2/64$ with $\log\cosh(tb') \le tg a_i^2/128$ yields the claimed contraction.
\end{proof}

To lift pair-level exponential contractions to the full cross-entropy $F_t$, the next lemma compares row-wise logarithms directly.

\begin{lemma}[Affected-entry loss comparison]\label{lem:row}
Partition the directed exponential terms $e^{-t m_{ij}}$ ($i \ne j$) into entries unchanged by a replacement and entries affected by it. Let $A$ and $B$ be the sums of the affected entries before and after replacement, respectively, and let $\rho$ be the largest total old row sum $\max_i \sum_{j \ne i} e^{-t m_{ij}}$. Then
\[
 F_t^{\mathrm{new}} - F_t^{\mathrm{old}} \le B - \frac{A}{1 + \rho}.
\]
\end{lemma}
\begin{proof}
For a given row $i$, let $U_i \ge 0$ be the sum of its unchanged entries and $V_i, V'_i \ge 0$ the sums of its old and new affected entries, so that $A = \sum_i V_i$, $B = \sum_i V'_i$, and $U_i + V_i \le \rho$. Because $\frac{d}{dx}\log(1+x) = (1+x)^{-1}$ lies in $[1/(1+\rho), 1]$ on $[0,\rho]$ and is at most $1$ on $[0,\infty)$, the mean value theorem gives
\[
 \log(1 + U_i + V'_i) - \log(1 + U_i) \le V'_i, \qquad
 \log(1 + U_i + V_i) - \log(1 + U_i) \ge \frac{V_i}{1 + \rho}.
\]
Subtracting the second inequality from the first and summing over $i \in [K]$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:actual}]
If $a_{\max} = 0$, then \eqref{eq:actualbound} is trivial. Otherwise sort the deviations in nonincreasing order as $a_{(1)} = a_{\max} > 0$, $a_{(1)} \ge \dots \ge a_{(K)}$, and append the sentinel $a_{(K+1)} = 0$. Let $\ell \in [K]$ be the first index such that $a_{(\ell+1)} \le \beta a_{(\ell)}$; such an index exists because $a_{(K+1)} = 0$. For every $1 \le k < \ell$, the choice of $\ell$ gives $a_{(k+1)} > \beta a_{(k)}$, and since $g \le 2$ implies $0 < \beta \le 1/8 < 1$, iterating this inequality yields
\[
 a_{(\ell)} \ge \beta^{\ell - 1} a_{\max} \ge \beta^{K-1} a_{\max} > 0.
\]

Replace precisely the $\ell$ classes in the top set $S$ corresponding to $a_{(1)}, \dots, a_{(\ell)}$. Every unordered pair $\{i,j\}$ with $i,j \notin S$ is unchanged. Every mixed pair with $i \in S$ and $j \notin S$ obeys $a_j \le a_{(\ell+1)} \le \beta a_{(\ell)} \le \beta a_i$, so Lemma~\ref{lem:onerepl} bounds its new pair mass by its old pair mass times $\exp(-tg a_i^2/128) \le \exp(-tg a_{(\ell)}^2/128)$. Every pair with $i,j \in S$ satisfies $\tfrac{tg}{16}(a_i^2 + a_j^2) \ge \tfrac{tg}{8} a_{(\ell)}^2 \ge \tfrac{tg}{128} a_{(\ell)}^2$, so Lemma~\ref{lem:tworepl} gives at least as much contraction. Summing over all affected pairs (which is nonempty since $K \ge 2$ and $|S| = \ell \ge 1$) shows that $A > 0$ and
\[
 B \le A \exp\!\left(-\frac{tg a_{(\ell)}^2}{128}\right).
\]
By global optimality of $(W,h)$ and Lemma~\ref{lem:row},
\[
 0 \le F_t^{\mathrm{new}} - F_t^{\mathrm{old}}
 \le A\left(\exp\!\left(-\frac{tg a_{(\ell)}^2}{128}\right) - \frac{1}{1+\rho}\right).
\]
Dividing by $A > 0$ and taking logarithms gives $tg a_{(\ell)}^2 / 128 \le \log(1+\rho)$, and combining this with $a_{(\ell)} \ge \beta^{K-1} a_{\max}$ proves \eqref{eq:actualbound}.

For the asymptotic rate \eqref{eq:actualrate} at fixed $d,K$, apply Theorem~\ref{thm:ce} (with $n=1, C=1$) to the one-feature global minimizer $(W,h)$. For all sufficiently large $t$,
\[
 g_* - \frac{\log(2K(K-1))}{t} \le g \le g_*, \qquad
 \rho \le (K-1)e^{-tg} \le 2K(K-1)^2 e^{-tg_*}.
\]
In particular, $g \ge g_*/2 > 0$ eventually, $\log(1+\rho) \le \rho = O_K(e^{-tg_*})$, and $\beta^{-1} = \max\{16/g, \sqrt{64t/g}\} = O_{g_*}(\sqrt{t})$. Substituting these estimates into \eqref{eq:actualbound} gives
\[
 a_{\max} = O_{K,g_*}\!\left(t^{(K-1)/2} \cdot t^{-1/2} e^{-tg_*/2}\right)
          = O_{K,g_*}\!\left(t^{(K-2)/2} e^{-tg_*/2}\right).
\]
Finally, along any convergent subsequence as $t \to \infty$, $a_{\max} \to 0$ (so every limiting feature equals its weight) and $g \to g_*$ by continuity; Theorem~\ref{thm:value} then identifies the limiting aligned classifier as an optimal Tammes code.
\end{proof}

At finite temperature, Theorem~\ref{thm:actual} also controls the classifier coherence directly: whenever $g > 0$, each directed margin gives
\[
 1 - \ip{w_i}{w_j}
 = m_{ij} - \ip{w_i - w_j}{h_i - w_i}
 \ge g - 2 a_{\max},
\]
so the maximum signed coherence of $W$ is at most $s_{d,K} + (g_* - g) + 2 a_{\max}$.

\section{Discussion, scope, and formal verification}
\label{sec:discussion}

\paragraph{Geometric takeaways.}
Two structural conclusions stand out for the balanced spherical unconstrained feature model. First, allowing feature vectors to vary independently of classifier weights buys no extra uniform margin capacity in any dimension $d \ge 2$ or class count $K \ge 2$: an aligned Tammes code already achieves the exact optimum $g_* = 1 - s_{d,K}$, and classical packing bounds govern both the fixed-dimensional margin decay $\Theta_d(K^{-2/(d-1)})$ and the exact low-temperature cross-entropy exponent. Second, the zero-temperature HardMax surrogate and the vanishing-temperature limit of actual cross-entropy behave differently whenever optimal Tammes codes admit rattlers: arbitrary HardMax optima can break both within-class collapse and self-duality on rattler classes, whereas exact global cross-entropy minimizers collapse within each class at every $t > 0$ and converge unconditionally to aligned Tammes codes as $t \to \infty$.

\paragraph{Scope and open questions.}
The model analyzed here optimizes independent unit vectors with equal sample counts per class, full softmax over all $K$ classes, and no class-dependent bias. Equal class counts are essential to the symmetric pair comparison in Section~\ref{sec:actual}; extending the unconditional selection theorem to imbalanced classes is open. Likewise, the exponential bound \eqref{eq:actualrate} is stated at fixed $d$ and $K$ (its prefactor grows with $K$ through $\beta^{-(K-1)}$), and it applies to exact global minimizers rather than bounded-ratio approximate minimizers or specific gradient-descent trajectories. Finally, the general optimizer-set conjecture of Jiang et al.~\cite{jiang}---whether every Softmax code is a Tammes code even when optimal Tammes codes admit two or more interacting rattlers---remains open.

\paragraph{Formal verification.}
The geometric and cross-entropy theorems of this paper are formally verified in Lean~4.36.0 against Mathlib (pinned revision \texttt{fc4f59e}) using the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry} in the proof development. The companion repository is structured as a Palomar-compatible Challenge/Solution pair (\texttt{Challenge.lean}, \texttt{Solution.lean}, \texttt{comparator.json}, and 19 proof modules in namespace \texttt{GNC}) together with a detailed \texttt{FORMAL-SCOPE.md}. Table~\ref{tab:lean} maps each numbered result in this paper to its checked declaration. Two deductions remain proved on paper only: the classical spherical cap-volume derivation of Theorem~\ref{thm:scale} (whereas the exact class-capacity and minimum-dimension equalities underlying Section~\ref{sec:scaling} are checked in \texttt{capacity\_equality} and \texttt{min\_dimension\_equality}) and the analytic limit $-\frac{1}{t}\log L_t^* \to g_*$ deduced directly from the formally checked sandwich \eqref{eq:rate}.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Manuscript result & Verified Lean declaration (namespace \texttt{GNC}) & Module \\
\midrule
Lem.~\ref{lem:projection} (projection char.) & \texttt{restDistance\_eq\_max\_min\_all} & \texttt{GNCConvexAll} \\
Thm.~\ref{thm:value} (exact value) & \texttt{fin\_optimum\_exists}, \texttt{softmax\_optimum\_exact} & \texttt{GNCOptimal}, \texttt{GNCConvexAll} \\
Lem.~\ref{lem:mid} (midpoint code) & \texttt{midpoint\_spherical\_code}, \texttt{midpoint\_contact\_alignment} & \texttt{GNCCore} \\
Prop.~\ref{prop:local} (near-contact) & \texttt{midpoint\_pair\_sharp} & \texttt{GNCSharpAlignment} \\
Thm.~\ref{thm:rattler} (self-duality) & \texttt{universal\_selfduality\_iff\_contact\_cover} & \texttt{GNCRattlerSphere} \\
Cor.~\ref{cor:sets} ($\le 1$ rattler) & \texttt{softmax\_argmax\_iff\_of\_at\_most\_one\_rattler} & \texttt{GNCConvexAll} \\
Sec.~\ref{sec:scaling} (capacity \& dim.) & \texttt{capacity\_equality}, \texttt{min\_dimension\_equality} & \texttt{GNCCapacity} \\
Thm.~\ref{thm:scale} (fixed-$d$ rate) & --- (classical cap-volume deduction) & Paper only \\
Thm.~\ref{thm:ce} (CE sandwich) & \texttt{optimal\_ce\_loss\_lower}, \texttt{\_upper} & \texttt{GNCCEOptimal} \\
Thm.~\ref{thm:ce} (near-opt.\ margin) & \texttt{near\_optimal\_ce\_general} & \texttt{GNCCEOptimal} \\
Thm.~\ref{thm:finitecollapse} (finite-$t$ collapse) & \texttt{finite\_temperature\_class\_collapse} & \texttt{GNCCECollapse} \\
Lems.~\ref{lem:tworepl}--\ref{lem:onerepl} (pair gains) & \texttt{midpoint\_pair\_avg\_gain}, \texttt{selectMidpoint\_mixed\_gain} & \texttt{GNCV2Pair} \\
Lem.~\ref{lem:row} (row comparison) & \texttt{row\_delete\_add\_bound}, \texttt{selective\_ce\_optimal\_bound} & \texttt{GNCV2CECompare} \\
Thm.~\ref{thm:actual}, \eqref{eq:actualbound} (row max) & \texttt{global\_ce\_alignment\_exact\_row\_max} & \texttt{GNCV2ExactRho} \\
Thm.~\ref{thm:actual}, \eqref{eq:actualbound} (proxy bound) & \texttt{global\_ce\_alignment\_quantitative} & \texttt{GNCV2Alignment} \\
Thm.~\ref{thm:actual}, \eqref{eq:actualrate} (exp.\ decay) & \texttt{global\_ce\_alignment\_decay}, \texttt{global\_ce\_alignment\_tendsto} & \texttt{GNCV2Decay} \\
Thm.~\ref{thm:actual} (accumulation) & \texttt{global\_ce\_accumulation} & \texttt{GNCV2Limit} \\
\bottomrule
\end{tabular}
\caption{Correspondence between numbered results in this manuscript and formally verified Lean~4.36.0 declarations in namespace \texttt{GNC}. All 17 headline declarations listed in \texttt{comparator.json} pass statement comparison and standard-axiom auditing against \texttt{Challenge.lean} and \texttt{Solution.lean}.}
\label{tab:lean}
\end{table}

\goodbreak
\section*{AI Usage Declaration}
GPT 6.3 Astra (OpenAI) was used substantively for mathematical exploration, proof development, Lean formalization, literature checking, and initial drafting. Gemini 4 Neon reviewed the manuscript and edited the exposition. All mathematical claims, formal proofs, and editorial decisions are the responsibility of the author.

\paragraph{License.}
This manuscript and its accompanying code are released under the Creative Commons Attribution 4.0 International license (CC BY 4.0).

\end{document}